\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[letterpaper,margin=1.00in,top=.93in,bottom=.92in,headheight=15pt]{geometry}
\usepackage[expansion=false]{microtype}
\definecolor{sea}{HTML}{134B5E}
\definecolor{copper}{HTML}{913F21}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Recovering a Dubins–Freedman split from one random measure},pdfauthor={Adam Guetz}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\section{\texorpdfstring{\textcolor{sea}{#1}}{#1}}}
\newcommand{\para}[1]{\par\smallskip\noindent{\bfseries\color{sea}#1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Prb}{\mathbb P}

\newcommand{\M}{\mathcal M}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\BL}{\mathrm{BL}}

\newcommand{\ind}{\mathbf1}
\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\Leb}{\mathsf m}
\newcommand{\dist}{d_{\BL}}
\newcommand{\dd}{\,\mathrm d}
\date{19 December 2026}
\makeatletter
\newcommand{\paperdate}{\@date}
\makeatother
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\thispagestyle{plain}
\noindent{\small\bfseries\sffamily\color{copper}RANDOM DISTRIBUTIONS\hfill\normalfont\small\sffamily\paperdate}
\par\vspace{9pt}
\noindent{\LARGE\bfseries\color{sea}Recovering a Dubins--Freedman split\\[4pt]from one random measure}
\par\vspace{7pt}
\noindent{\sffamily\bfseries Adam Guetz}\enspace{\small\sffamily Learned Response Labs}
\par\vspace{12pt}
\noindent
We give a direct argument for Allaart and Mauldin's Conjecture~4.2.
In the Dubins--Freedman construction, distinct vertical fibers give
mutually singular laws outside four cases of equality. Each interval
splits at the same fraction of its length, while its mass splits in a fresh
random proportion. Can one rule recover both the split and the law of
the proportion from one random measure? If both children can receive
positive mass together, one Borel rule works, with one answer for all
models giving Lebesgue measure. If independent tosses of a coin with
known bias in $(0,1)$ send all mass to one child at each step, any two
splits can still be distinguished almost surely. Yet under any prior density
even a countable list of guesses misses the split almost surely. We compute
the local dimension of the posterior.

\topic{What one observation determines}\label{sec:results}
Let $\M$ denote the probability measures on $[0,1]$ with their weak topology.
For $(a,\eta)\in(0,1)\times\M$ take independent $Y_v$ of law $\eta$ at the
vertices of the infinite binary tree. A cell of length $l$ and mass $m$ has
left child of length $al$ and mass $Y_vm$. Its right child takes the remaining
length and mass. Starting with $[0,1]$ of mass one, these masses specify a
measure on addresses. Map each address to the unique point in its nested cells.
Write $M$ for the resulting random measure and $P_{a,\eta}$ for its law.
This is the Dubins--Freedman construction with base measure $\delta_a\otimes\eta$
on a vertical fiber. All observations here are of the full measure in the
original spatial coordinates. No tree labels are supplied.

\begin{theorem}[Pairwise classification]\label{thm:pair}
For $0<a<b<1$ the laws $P_{a,\eta}$ and $P_{b,\zeta}$ are mutually singular
except in the four rows below. Within a row the laws coincide.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
$\eta$ & $\zeta$ & Observation under the common law\\ \midrule
$\delta_0$ & $\delta_0$ & $\delta_1$\\
$\delta_1$ & $\delta_1$ & $\delta_0$\\
$\delta_a$ & $\delta_b$ & Lebesgue measure $\Leb$\\
$\Ber(a)$ & $\Ber(b)$ & $\delta_U$, with $U$ uniform\\
\bottomrule
\end{tabular}
\end{center}
Here $\Ber(a)$ gives mass $a$ to one. On a prescribed fiber $a$, distinct
mass laws always give mutually singular laws of the observation.
\end{theorem}

For a common, fixed split, Dubins and Freedman~\cite[Theorem 8.1]{DF}
proved strict singularity for distinct laws on the open fiber.
Freedman~\cite{F} allowed mass at the endpoints as well.
Allaart and Mauldin~\cite[Theorems 3.1 and 4.1]{AM} gave a common recovery
rule on a prescribed open fiber and classified equality across fibers.
They asked whether different splits give mutually singular laws outside
the four cases above. This is Conjecture~4.2 on page~4 of Allaart's copy
and the question after Theorem~3.1 on page~4 of Mauldin's.
We use Allaart's numbering.

\para{A change of quantifiers.}
A test for two proposed models may depend on both proposals. Can we
choose one rule before any proposals are made, and recover the model
from the measure alone?
\newpage

\begin{theorem}[One rule for the diffuse observations]\label{thm:all}
There is a single Borel rule $D$ such that for each $(a,\eta)$ with $\eta((0,1))>0$, almost surely
\[
 D(M)=(a,\eta)\quad\text{if }\eta\ne\delta_a,\qquad
 D(M)=\ast\quad\text{if }\eta=\delta_a .
\]
For fixed $a$, another Borel rule recovers $\eta$ for \emph{all} mass laws, including endpoint laws.
\end{theorem}

After identifying all models that give Lebesgue measure, the diffuse
family is completely orthogonal in the sense of Mauldin, Preiss and
von Weizs\"acker~\cite{MPW}. This answers the vertical-fiber case of
\cite[Question 3.2]{AM} with the necessary identification of diagonal
laws. Allowing the spatial split to vary from vertex to vertex remains
a different problem.

\begin{theorem}[The point-valued obstruction]\label{thm:obstruction}
Fix $0<p<1$. Even on $\{(a,\Ber(p)):0<a<1,\ a\ne p\}$, there is no
single Borel rule recovering $a$ almost surely for every member.
In fact, mixtures obtained by choosing $a$ uniformly on any two nonempty
open subintervals of $(0,1)$ are equivalent.
\end{theorem}

Now draw the split at random, keeping the left-step probability $p$ known.

\begin{corollary}[Zero probability of an exact guess]\label{cor:guess}
Let $0<p<1$ and draw $A$ from any probability density on $(0,1)$.
Given $A=a$, observe $M\sim P_{a,\Ber(p)}$, a point mass $\delta_X$.
The posterior law of $A$ given $X$ is almost surely atomless. For any
sequence of Borel estimators $D_j$,
\[
       \Prb\{ A\in\{D_1(M),D_2(M),\ldots\}\}=0 .
\]
\end{corollary}

\para{The geometry of uncertainty.}
For a uniform prior on an open interval $I$, the posterior in
\eqref{eq:posterior} charges every open subinterval of $I$ for every
$0<x<1$. A set of length zero carries its entire mass. If $p\in\overline I$,
every set of full posterior mass has Hausdorff dimension one. At a posterior-typical
split $a$ the local dimension (Theorem~\ref{thm:dimension}) is
\[
 d_p(a)=\frac{H(p)}{\chi(a,p)}
       =\left(1+\frac{D_{\mathrm{KL}}(\Ber(p)\Vert\Ber(a))}{H(p)}\right)^{-1}.
\]
Here $H$ is binary entropy and $D_{\mathrm{KL}}$ is relative entropy.
The exponent is almost surely below one. Even with $x$ fixed, no single
value of the exponent has positive posterior probability. In particular
the posterior is not exact-dimensional.
Changing the coin bias gives equivalent laws of $X$ but mutually singular
posteriors at the same $x$ (Corollary~\ref{cor:bias}).

The distinction between pairwise separation and one recovery rule is
classical \cite[Example 1.4 and the following comment]{MPW}. Burgess and
Mauldin~\cite[Theorem~1]{BM} imply recovery on \emph{some} perfect set.
Proposition~\ref{prop:thin} gives a condition on a \emph{prescribed} set.

The distribution function of a coded point in Section~\ref{sec:obs}
is $S_{p,a}$ in the notation of~\cite[(4.1)]{AM}. The identity criterion
on the whole interval is due to Dubins and Savage, as recorded in
\cite[(4.2)]{AM}. Lemma~\ref{lem:rigid} needs rigidity on every subinterval.

A diffuse measure either admits
repeated rescalings at a fixed endpoint or supplies arbitrarily many
different boundaries of its support. In the first case we compare the
rescalings on two possibly incommensurable grids. In the second case we
learn the split from many boundary locations. Only absolute continuity
for each finite list of locations will be needed. A point mass supplies
just one location.

\newpage
\topic{Addresses and visible mass fractions}\label{sec:obs}
Write $S_{a,0}(x)=ax$ and $S_{a,1}(x)=a+(1-a)x$. For a word $v$,
$S_{a,v}$ is the composition in address order, with the first symbol
outermost, and $I_{a,v}=S_{a,v}([0,1])$. The address map is $\pi_a$.
Write $B_{a,p}$ for the distribution of the coded point when the digits
are independent with probability $p$ of going left. For $0<p<1$ this law
is atomless and has full support. Indeed every cylinder has positive
mass, the largest mass at depth $n$ tends to zero, and a point has at
most two addresses. Also $B_{a,a}=\Leb$, $B_{a,1}=\delta_0$ and
$B_{a,0}=\delta_1$.

Write $r=\Prb(Y>0)$ and $s=\Prb(Y=1)$ for $Y\sim\eta$. Independence gives
\begin{equation}\label{eq:means}
 \E M=B_{a,\E Y},\qquad
 \min\supp M\sim B_{a,r},\qquad
 \max\supp M\sim B_{a,s}.
\end{equation}
For the minimum, always enter the leftmost child of positive mass. The
next split is fresh. For the maximum, enter the rightmost such child.
These paths give the extrema because all their neighborhoods have
positive mass and every cell strictly beyond the path has zero mass.

Write $m_v$ for the address mass of $v$. If $\eta((0,1))>0$, then
\[
 \E\sum_{|v|=n} m_v^2=\big(\E[Y^2+(1-Y)^2]\big)^n.
\]
This is summable, so the largest cylinder mass tends to zero almost surely
and $M$ is diffuse. Otherwise there is one occupied path, and the observation
is $\delta_X$ with $X\sim B_{a,\E Y}$. In every case the countably many
internal boundaries of the true cells have zero mass almost surely, by
the mean in~\eqref{eq:means}.

\begin{lemma}[Known split]\label{lem:known}
There is a jointly Borel function $H(a,M)$ recovering $\eta$ almost surely
under $P_{a,\eta}$.
\end{lemma}
\begin{proof}
Start at the root. On a visited cell read its left-child mass divided by
its own mass. Enter the left child if the fraction is positive and the
right one otherwise. Use an arbitrary default for an undefined ratio.
On the true tree the ratios are the actual splits. The path always
enters an occupied cell and its choice uses only previously revealed
variables. The fractions are therefore independent with common law
$\eta$. Their empirical weak limit gives $H$, with an arbitrary default
when the limit fails to exist. Evaluation on intervals with moving
endpoints is jointly Borel by integration of indicators. The finite
choices and the limit are Borel as well.
\end{proof}

For later use, $(a,\eta)\mapsto P_{a,\eta}$ is continuous. Replace each
depth-$n$ cell by a point at its left end carrying its address mass.
The finite construction depends continuously in law on the parameters,
and its error against any one-Lipschitz function is bounded by
$\max(a,1-a)^n$, locally uniformly in $a$. This also proves continuity of
$(a,p)\mapsto B_{a,p}$.

\topic{Rigidity of a coded point}\label{sec:rigid}
For an interval $J=[l,l+h]$ of positive mass and length, write
$R_J\mu$ for its normalized restriction transported by $x\mapsto(x-l)/h$.
The two branches of $B_{a,p}$ have exact self-similarity under this
operation. We need a converse for intervals that need not be cells.

\begin{lemma}[Interval rigidity]\label{lem:rigid}
Suppose $a,b,p,q$ are interior parameters. If $R_J B_{a,p}=B_{b,q}$
for a nondegenerate interval $J$, then either $p=a$ and $q=b$, or
$(a,p)=(b,q)$.
\end{lemma}
\begin{proof}
Put $\mu=B_{a,p}$. At every internal cell split, the one-sided limits
of log mass divided by log radius, on the right and left respectively,
are
\[
 \alpha=\frac{\log p}{\log a},\qquad
 \beta=\frac{\log(1-p)}{\log(1-a)}.
\]
Indeed on the right one iterates a left branch, and on the left a right
branch. Monotonicity fills the gaps between successive geometric radii.
The two exponents coincide only for $p=a$, since
$a^\alpha+(1-a)^\alpha=1$ forces $\alpha=1$ in that case.

At a point of $(0,1)$ other than an internal cell boundary the address
changes digit infinitely often. In the parent cell preceding a change
$01$ or $10$, the relative position lies between $a^2$ and
$1-(1-a)^2$. Take radii equal to
$\frac12\min(a^2,(1-a)^2)$ times the lengths of those cells.
At these radii both one-sided masses are comparable to the parent mass,
since intervals of that fixed relative length have a uniform positive
lower mass by compactness and full support. Distinct one-sided limiting
exponents are impossible there.

If $p=a$, the restriction is uniform and $q=b$. Otherwise choose an
internal split strictly inside $J$. The ordered unequal exponents survive
the affine rescaling, so its image must be an internal split of $B_{b,q}$
with the same ordered pair of exponents. Both $x=a,b$ solve
\[
 x^\alpha+(1-x)^\beta=1.
\]
For $\alpha\ne1$ the function
$\log(1-x^\alpha)/\log(1-x)$ is strictly monotone. It is the weighted
average on $(0,x)$, with weight $(1-t)^{-1}$, of the ratio of derivatives
\[
 \frac{\alpha t^{\alpha-1}(1-t)}{1-t^\alpha}
   =\alpha\,\frac{u-1}{u^\alpha-1},\qquad u=1/t.
\]
The ratio is strictly monotone by strict convexity or concavity of the power
function. Hence the equation has at most one interior solution.
This gives $a=b$ and then $p=q$.
\end{proof}

We use the bounded Lipschitz distance $\dist$ (test functions bounded by
one with Lipschitz constant at most one). For probability vectors $u,v$
write $A(u,v)=\sum_i\sqrt{u_iv_i}$ for their affinity. A separation
estimate will serve both the singularity proof and the recovery rule.

\begin{lemma}[Uniform loss of affinity]\label{lem:aff}
Let the pairs $(a,p),(b,q)$ range over a compact subset $K$ of
$(0,1)^2$. Put $\mu=B_{a,p}$ and $\nu=B_{b,q}$. Given $\epsilon>0$,
restrict to pairs with $\dist(\mu,\nu)\ge\epsilon$. There are $D\ge1$
and $0<\theta<1$, uniform over these pairs, with the following property.
On the depth-$D$ spatial cells of $b$, the mass vectors of
$R_J\mu$ and $\nu$ have affinity at most $\theta$ for every nondegenerate
interval $J$. In particular, the depth-$k$ mass vectors of $\mu,\nu$
on the $b$ grid have affinity at most $\theta^{\lfloor k/D\rfloor}$.
\end{lemma}
\begin{proof}
If the first conclusion fails, take depths tending to infinity and
pairs and intervals $J_i$ with affinities tending to one. Pass to a
subsequence on which the pairs converge in $K$, writing $\mu,\nu$ for
the limiting laws. The mass vectors have total variation tending to
zero by Cauchy--Schwarz. Since the meshes tend uniformly to zero,
$R_{J_i}\mu_i$ converges weakly to $\nu$.

Choose a cell of the first grid containing the midpoint of $J_i$,
stopping at the first generation at which the cell length is at most
$|J_i|/4$. It lies inside $J_i$, and its length is at least
$\kappa |J_i|/4$ if the contraction factors are bounded below by
$\kappa>0$. In rescaled coordinates take a further subsequence on which
these subintervals converge to a nondegenerate interval $I$. Normalized
restriction to each such subinterval gives exactly $\mu_i$. Passing
to the limit gives $R_I\nu=\mu$, since $\nu$ is atomless and has full
support. Lemma~\ref{lem:rigid} contradicts the separation.

Now apply the first conclusion on every $b$-cell, on which the second
measure rescales to $\nu$. The affinity of a refinement is the sum
over parents of the geometric means of the parent masses times the
corresponding conditional affinities. Each group of $D$ levels gives
a factor at most $\theta$. Additional levels cannot increase affinity.
\end{proof}

\begin{corollary}\label{cor:orth}
Two different coded point laws are mutually singular.
\end{corollary}
\begin{proof}
Any common submeasure has total mass bounded by the affinity on every
finite partition. Lemma~\ref{lem:aff} makes this mass zero for distinct
interior laws. Endpoint laws are point masses at zero or one.
\end{proof}

\topic{Singularity across vertical fibers}\label{sec:pair}
\begin{proof}[Proof of Theorem~\ref{thm:pair}]
The prescribed-fiber assertion follows from Lemma~\ref{lem:known}.
Write $P=P_{a,\eta}$ and $Q=P_{b,\zeta}$, and suppose they admit
a common absolutely continuous probability $R$, meaning $R\ll P$ and
$R\ll Q$. Such a law exists exactly when they are not singular.
The point-mass cases follow from Corollary~\ref{cor:orth} and
Lemma~\ref{lem:rigid}, and point masses are distinguishable from diffuse
observations. Hence suppose that both models are diffuse.

The two laws of the minimum must coincide, and likewise those of the
maximum, by~\eqref{eq:means} and Corollary~\ref{cor:orth}. If both
extrema were random, each of their laws would be uniform by
Lemma~\ref{lem:rigid}, which would force $r=s=a$. This contradicts
$r-s=\Prb(0<Y<1)>0$. Thus either the minimum is zero or the maximum is
one almost surely. Reflect if necessary so that the minimum is zero.
Then every leftmost cell is occupied in both models.

\para{Comparing endpoint views.}
For $0<t\le1$ let $T_t=R_{[0,t]}$, with a fixed default in the zero-mass
case. Under $P$, $T_{a^n}M$ is a fresh subtree with law $P$, independent
of the splits in the first $n$ generations. Consequently
\begin{equation}\label{eq:ac}
 (T_{a^n})_\# R\longrightarrow P\quad\text{in total variation}.
\end{equation}
Indeed pull back the density $\mathrm dR/\mathrm dP$ to the split
variables. Its conditional expectation given the first $n$ generations
converges in $L^1$ to the density, and using that conditional expectation
as the weight gives the exact subtree law. The same argument applies
with $b,Q$.

Choose $n,m\to\infty$ with $t=a^n/b^m\le1$ tending to one. For a
rational log ratio take common powers. Otherwise take
$m=\lfloor n\log a/\log b\rfloor$ along a subsequence with fractional part
tending to zero. Then $T_{a^n}=T_t T_{b^m}$ almost surely under $R$.
The right side has law approaching $Q$ weakly by~\eqref{eq:ac} for $b$,
contraction of total variation and $T_t\mu\to\mu$ for $\mu\{1\}=0$.
Thus $P=Q$.

\para{Equality.}
We include the calculation to specify exactly where the identity case enters.
Return to the original orientation $a<b$. Equality of mean measures
forces $\E Y=a$ and $\E Z=b$ for $Z\sim\zeta$. Let $F(x)=M([0,x])$.
Compute the covariance of $F(a),F(b)$ by conditioning first at each
of the two possible roots. The conditional means are
$Y+(1-Y)(b-a)/(1-a)$ for $F(b)$ in the first model and $(a/b)Z$
for $F(a)$ in the second. Hence
\[
 \frac{1-b}{1-a}\Var Y=\frac ab\Var Z,\qquad
 c=\frac{\Var Y}{a(1-a)}=\frac{\Var Z}{b(1-b)}.
\]
The second moment of $F(a^n)$ is $(\E Y^2)^n$. Monotonicity between
successive powers gives
\[
 \lim_{x\downarrow0}\frac{\log\E[F(x)^2]}{\log x}
   =\frac{\log\E Y^2}{\log a}=\frac{\log\E Z^2}{\log b}=:w .
\]
If $0<c<1$, then $1<w<2$ and $c=1-(1-x^{w-1})/(1-x)$ for both
$x=a,b$. The right side is strictly increasing by strict concavity
of $x^{w-1}$. The case $c=1$ would require endpoint-valued fractions,
so $c=0$ and the mass fractions equal the length fractions. Conversely
the four rows have the displayed common laws by construction.
\end{proof}

\begin{corollary}[Horizontal fibers]\label{cor:horizontal}
For distinct prescribed horizontal fibers the transposed four rows
are again the only coincidences, with mutual singularity in all other cases.
\end{corollary}
\begin{proof}
The reflection identity of \cite[\S4, before Corollary 4.3]{AM} sends the
law for a base measure to that for its transpose by generalized inversion
of the distribution function. This is a Borel operation, as can also be
seen by computing the inverse from rational levels, using the right
continuous convention. Pull back the separating event from the vertical
case. Equality in the four cases follows by the same identity in reverse.
\end{proof}

\topic{A common rule at an occupied endpoint}\label{sec:zooms}
The common law in~\eqref{eq:ac} depends on a particular pair of models.
To construct a single decoder we need typical sets that cannot overlap
even at an exceptional position chosen after seeing the data.
For the moment restrict to diffuse models in which $\min\supp M=0$
almost surely. In this section $P=P_{a,\eta}$ and $A=-\log a$.

Take a countable uniformly dense family $\mathcal F$ of real continuous
functions on the compact metric space $\M$, adjoining the functions
\[
 G_k(\mu)=\int (1-k(1-x))_+\,\mu(\mathrm dx),\qquad k=1,2,\ldots .
\]
Use the following test for typicality, for each $F\in\mathcal F$,
writing $PF=\int F\dd P$.
\begin{equation}\label{eq:fourier}
 \lim_{N\to\infty}\sup_{\lambda\in[0,2\pi]}
 \frac1N\left|\sum_{n=1}^N
  \big(F(T_{e^{-nA}}\mu)-PF\big)e^{in\lambda}\right|=0.
\end{equation}
We also require $\mu$ diffuse with minimum of support zero.
All these requirements are jointly Borel in $(a,\eta,\mu)$.
The supremum uses only rational frequencies by continuity. Diffuseness
can be tested by the largest mass on successive dyadic partitions.

\begin{lemma}\label{lem:fourier}
For each model under consideration, $P$-almost every observation satisfies
the test.
\end{lemma}
\begin{proof}
Replace each observed subtree by its depth-$l$ atomic approximation as in
Section~\ref{sec:obs}, and center $F$ at the corresponding expectation.
The error in the average is uniform in $N,\lambda$ and tends to zero
as $l\to\infty$ by uniform continuity. At fixed $l$ the approximants
indexed by $n$ in one residue class modulo $l$ use disjoint generations
of splits. They are independent and identically distributed in this class.
At each frequency, Hoeffding's inequality for the real and imaginary
parts in each class bounds the probability of a deviation larger than
$\varepsilon N$ in the full sum by $C_l e^{-c_{l,\varepsilon} N}$ for
fixed $F$. A grid of mesh at most $N^{-2}$ costs $O(N^2)$ points.
The normalized sum has Lipschitz constant $O_F(N)$ in frequency.
Summability proves the test for each fixed approximation and then
for the countable family.
\end{proof}

\begin{lemma}[Matching scales]\label{lem:match}
If one observation passes the tests for $A,P$ and $B,Q$, then $P=Q$.
\end{lemma}
\begin{proof}
Write $U_n=T_{e^{-nA}}\mu$ and $V_m=T_{e^{-mB}}\mu$.
Take $0<\delta<\min(A,B)/3$ and weight pairs with
$0<nA,mB\le T$ by
\[
 w_{nm}=\left(1-\frac{|nA-mB|}{\delta}\right)_+ .
\]
Let brackets denote the weighted mean, divided by the sum of all weights.
Apart from a bounded number of boundary terms, the row sums are the
values at $nA$ of the continuous $B$-periodic function
$\sum_{h\in\mathbb Z}(1-|x-hB|/\delta)_+$. Its mean along $nA$ is
positive. For a rational ratio the two grids meet periodically.
For an irrational ratio the mean is $\delta/B$, by averaging each
trigonometric polynomial as a geometric sum and using uniform approximation.
Thus for fixed $\delta$ total weight is asymptotic to a positive constant
times $T$. The column sums admit the analogous description. Applying
\eqref{eq:fourier} to trigonometric approximations to these periodic
weights gives
\begin{equation}\label{eq:match}
 \lim_{T\to\infty}\langle F(U_n)\rangle=PF,\qquad
 \lim_{T\to\infty}\langle F(V_m)\rangle=QF .
\end{equation}
In particular no additional test indexed by the other model is required.

On a positive-weight pair the smaller spatial interval is obtained from
the larger by restricting to a proportion $t\ge e^{-\delta}$.
For the view $\xi$ on the larger interval, restriction and rescaling cost
\[
 \dist(T_t\xi,\xi)\le 2\xi((t,1])+1-t.
\]
The first term bounds the cost of deleting and renormalizing the tail,
and the second bounds the displacement of the surviving points.
For $\delta<1/(2k)$ the tail is bounded by $2G_k(\xi)$. Hence
\[
 \limsup_{T\to\infty}\langle\dist(U_n,V_m)\rangle
 \le \delta+4(PG_k+QG_k).
\]
As $k$ increases, the two expectations tend to zero because the models
are diffuse. Taking $k$ large and then $\delta$ small in~\eqref{eq:match},
uniform continuity gives $PF=QF$ for every $F$ in the family.
\end{proof}

\para{From a test to a statistic.}
In the set of parameters with $\eta((0,1))>0$ and $\eta\{0\}=0$,
retain only one representative, say $(1/2,\delta_{1/2})$, of the identity
models. The graph of passing triples is Borel. Its projection
$(a,\eta,\mu)\mapsto\mu$ is one-to-one by Lemma~\ref{lem:match} and
Theorem~\ref{thm:pair}. The Lusin--Souslin theorem makes the image and
the inverse Borel. Use this inverse on the image, labeling the identity
by $\ast$, and give an arbitrary default elsewhere. Lemma~\ref{lem:fourier}
gives probability one for every parameter separately. This argument
does not intersect uncountably many events of probability one.

Whenever only the right endpoint is occupied, reflect $x\mapsto1-x$,
apply this rule and reflect the parameter back by $(a,Y)\mapsto(1-a,1-Y)$.
Both endpoint conditions are Borel conditions on $\mu$.

\topic{Reading the split from interior boundaries}\label{sec:interior}
The remaining diffuse models have $0<s<r<1$ in~\eqref{eq:means}.
The support avoids every prescribed point almost surely. For a fixed
address, the probability its first $n$ cells are occupied is at most
$\max(r,1-s)^n$. If the point belongs to the support, at least one of
its at most two addresses has all its cells occupied. In particular
almost surely the support misses every rational point.

\begin{lemma}[Many boundary observations]\label{lem:window}
For each $L\ge1$ one can choose, by the same Borel rule for all these
models, $L$ locations $X_1,\ldots,X_L$ with joint distribution absolutely
continuous with respect to $B_{a,r}^{\otimes L}$, and $L$ locations
$Z_1,\ldots,Z_L$ with joint distribution absolutely continuous with
respect to $B_{a,s}^{\otimes L}$.
\end{lemma}
\begin{proof}
In a fixed enumeration take the first $L$-tuple of open rational intervals
with disjoint closures in $(0,1)$ and positive mass in every interval.
Such a tuple exists for diffuse observations. Take the first and last
support points in each interval as $X_i,Z_i$. Equivalently use the
infimum and supremum of the support of each restricted measure, so that
these are Borel choices. The selected points lie inside the intervals
almost surely by rational avoidance.

For the minima choose, in the \emph{true} spatial grid, an occupied cell
around each minimum small enough to lie inside its interval. Each
minimum is the image of the minimum in that cell's own subtree.
For any fixed tuple of such incomparable words, the corresponding
subtrees, defined even if their cells are unoccupied, are independent.
Their minima mapped into the cells have the product of the laws
$B_{a,r}$ conditioned on the respective cells. This product is absolutely
continuous with respect to $B_{a,r}^{\otimes L}$. The event that the
selected vector lies in a product-law null set is contained, up to a
null set, in a countable union of these fixed-tuple null events.
The same reasoning applies to the maxima. Selection may bias the laws.
\end{proof}

To compare locations without knowing their spatial grid, we first
convert the affinity estimate to ordinary binary digits.

\newpage
\begin{proposition}[Separation on a common grid]\label{prop:dyadic}
Let $K_j=[1/j,1-1/j]^2$ with $j\ge3$. Denote the vector of masses on
the $2^n$ equal intervals by $\mu^{[n]}$ (assign grid boundaries to
the right, including $1$ in the last interval). For
$\mu,\nu$ from $K_j$ with $\dist(\mu,\nu)\ge\epsilon>0$,
\[
 A(\mu^{[n]},\nu^{[n]})\le C e^{-c n}
\]
for constants $C,c>0$ depending only on $j,\epsilon$.
\end{proposition}
\begin{proof}
There is a uniform interval estimate
\begin{equation}\label{eq:frost}
 \mu(I)\le C_j |I|^\gamma,\qquad
 \gamma=\frac{-\log(1-1/j)}{\log j}>0 .
\end{equation}
Stop each address the first time its cell has length at most $|I|$.
Such cells have length at least $|I|/j$, depth at least
$\log(1/|I|)/\log j$ and mass at most $|I|^\gamma$.
At most $j+2$ of them meet the interior of $I$ in positive length.

Let $b$ be the spatial parameter of $\nu$. From each dyadic bin assign
its midpoint to a depth-$k$ cell of the $b$ grid. Compared to observing
that cell directly, each of the two error probabilities is at most
$C'_j 2^k 2^{-\gamma n}$ by~\eqref{eq:frost} near the cell boundaries.
The assigned distributions differ from the true cell distributions
in total variation by at most these errors. The Euclidean distance
between square-root mass vectors is at most the square root of twice
total variation. Consequently coarsening, followed by Lemma~\ref{lem:aff},
gives
\[
 A(\mu^{[n]},\nu^{[n]})
 \le \theta^{\lfloor k/D\rfloor}+C''_j(2^{k-\gamma n})^{1/2}.
\]
Take $k=\lfloor\gamma n/2\rfloor$.
\end{proof}

\para{Precision before sample size.}
The lists in Lemma~\ref{lem:window} can change completely with their length.
Fix a tolerance and a sufficiently long list. As we read more digits of
that same list, the event of exceeding the tolerance infinitely often has
product probability zero. Absolute continuity transfers this null event
regardless of selection bias. Only then do we let the list length grow.

\begin{lemma}[Learning a coded law]\label{lem:learn}
Suppose an array of points $(x_{L,i}:1\le i\le L,\ L\ge1)$ has, for
each $L$, row law absolutely continuous with respect to $\mu^{\otimes L}$
for one unknown $\mu=B_{a,p}$ with $a,p$ interior. There is one Borel
statistic of the array that returns $\mu$ almost surely.
\end{lemma}
\begin{proof}
Fix $j$ and suppose the parameters belong to $K_j$.
Choose a rectangular parameter net in $K_j$ of mesh at most $2^{-Dn}$
with cardinality at most $C_j2^{2Dn}$, for a sufficiently large fixed
integer $D=D_j$. We first justify the precision required. If $\mu'$
is a nearest grid law, then
\begin{equation}\label{eq:net}
 d_{\TV}(\mu^{[n]},(\mu')^{[n]})\le C_j e^{-c_j n}.
\end{equation}
Indeed, couple the first $h n$ digits using common uniforms, with $h$
a positive integer. The probability of any mismatch is at most
$h n\,2^{-Dn}$ using the sup norm in parameter space. On agreement,
the two coded points are within $j2^{-Dn}+(1-1/j)^{h n}$.
Changing one map changes its value by at most the parameter error,
and the preceding maps contract this change geometrically.
Take $D\gamma>2$ and $h\gamma\log_2(1/(1-1/j))>2$. The probability
of crossing a dyadic boundary is then exponentially small by summing
\eqref{eq:frost} over the boundaries, proving~\eqref{eq:net}.

For row $L$ and resolution $n$ select the grid law
$\widehat\mu_{j,L,n}$ maximizing the product of the $L$ observed bin
probabilities, using a fixed order at ties. Under independent observations
from $\mu'$, a given candidate $\nu$ at distance at least $1/j$ from
$\mu$ beats or ties $\mu'$ with probability at most
\[
 A((\mu')^{[n]},\nu^{[n]})^L\le (C e^{-cn})^L.
\]
This is Markov's inequality for the square root of the likelihood ratio.
For large $n$ the two candidate laws in the affinity are separated by
at least $1/(2j)$ by uniform continuity, so Proposition~\ref{prop:dyadic}
applies. A union bound costs $C_j2^{2Dn}$. Changing the product law
back to $\mu^{\otimes L}$ costs at most $LC_j e^{-c_j n}$ by~\eqref{eq:net}.
Thus for any sufficiently large \emph{fixed} $L$ the probability of an
error of size at least $1/j$ is summable in $n$.

Under $\mu^{\otimes L}$ almost every row therefore has eventual error
less than $1/j$. This probability-one assertion transfers by absolute
continuity, without transferring any finite error bound. Intersect over
the countably many eligible $(j,L)$. For each positive integer $d$ take
\[
 m_d=\limsup_{j\to\infty}\ \limsup_{L\to\infty}\
           \limsup_{n\to\infty}\int x^d\,\widehat\mu_{j,L,n}(\mathrm dx).
\]
For every sufficiently large $j$ the two inner limits superior differ
from the true moment by at most $d/j$, since $x^d/d$ is an admissible
test function. Thus $m_d$ is the true moment. The moment map on $\M$
is continuous and injective by polynomial approximation. Its inverse
on its compact image is continuous. Use a default for other sequences.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:all}]
In the interior case apply Lemma~\ref{lem:learn} to the two arrays from
Lemma~\ref{lem:window}. At least one of $B_{a,r}, B_{a,s}$ is nonuniform,
since $r>s$. The map $(a,p)\mapsto B_{a,p}$ is continuous and injective
off $a=p$ by Lemma~\ref{lem:rigid}. On this domain the inverse is Borel
by Lusin--Souslin. Use the first nonuniform law to obtain $a$, and
then apply Lemma~\ref{lem:known}. The endpoint rules in
Section~\ref{sec:zooms} cover the other diffuse observations.
Every selection or inverse can use a fixed Borel default outside its
specified domain.
\end{proof}

\topic{Why one random point is different}\label{sec:dirac}
Fix $0<p<1$. Write $\nu_p$ for the product law of the address $\omega$
with probability $p$ of a zero. For a given split $a$ the observed
location $X=\pi_a(\omega)$ has law $B_{a,p}$. We keep the address fixed
and vary $a$.

\para{Inverting an address.}
Write $x_i(a)$ for the position coded by the tail after $i$ digits.
On any compact subinterval of $(0,1)$ the function $a\mapsto x_0(a)$
is continuously differentiable. Indeed the derivative of the $i$th
increment in the series of left endpoints is bounded by $C i\rho^{i-1}$
for some $\rho<1$ on this subinterval, uniformly in the address.
Differentiating the recursion gives
\[
 J(a,\omega):=x'_0(a)=\sum_{i\ge1}
 \left(\prod_{h<i} l_{\omega_h}(a)\right)
 \begin{cases}
  x_i(a)&\omega_i=0,\\
  1-x_i(a)&\omega_i=1,
 \end{cases}
 \qquad l_0(a)=a,\quad l_1(a)=1-a .
\]
With $y=x_0(a)$, the first term is $y/a$ or $(1-y)/(1-a)$.
Summing a geometric majorant gives the other bound in
\begin{equation}\label{eq:slope}
       \min(y,1-y)\le J(a,\omega)\le 1/\min(a,1-a).
\end{equation}
If both digits occur then $0<y<1$. The first zero, say at position $k$,
gives $y\le k a$, and the first one at position $h$ gives
$1-y\le h(1-a)$. Thus every such address gives an increasing $C^1$
bijection of $(0,1)$ onto itself with positive derivative.

For $0<x<1$ let $T_x(\omega)$ solve $\pi_{T_x(\omega)}(\omega)=x$
and put $\Lambda_x=(T_x)_\#\nu_p$. Give $T_x$ the value $1/2$ on the
two constant addresses of probability zero. On the remaining addresses,
$T_x(\omega)\le a$ if and only if $\pi_a(\omega)\ge x$, proving joint
Borel measurability. In particular
\begin{equation}\label{eq:inverse}
       \Lambda_x((0,a])=B_{a,p}([x,1]).
\end{equation}
Each fiber of $T_x$ outside the two exceptions consists of at most two
addresses, so $\Lambda_x$ is atomless. It charges every open interval
$(c,d)\subset(0,1)$. Indeed, code $x$ at any $a$ strictly between $c,d$.
For interior endpoints the strict inequalities
$\pi_c(\omega)<x<\pi_d(\omega)$ persist on a whole cylinder by continuity.
Such a cylinder has positive probability. Smaller intervals handle
the endpoints.

\begin{proof}[Proofs of Theorem~\ref{thm:obstruction} and Corollary~\ref{cor:guess}]
Draw the split independently of the address with Borel density $f$.
Change variables from $a$ to $x=\pi_a(\omega)$ at fixed address.
For every Borel set $E\subset(0,1)$ the joint law is
\begin{equation}\label{eq:posterior}
  \Prb(A\in E,X\in\mathrm dx)=N_x(E)\,\mathrm dx,\qquad
  N_x(E)=\int_{\{T_x\in E\}}
  \frac{f(T_x(\omega))}{J(T_x(\omega),\omega)}\,\nu_p(\mathrm d\omega).
\end{equation}
The integral omits the two constant addresses. Tonelli gives a Borel
kernel, and $m(x)=N_x((0,1))$ integrates to one. Where $0<m(x)<\infty$,
$Q_x=N_x/m(x)$ is a version of the posterior, completed by a fixed
default elsewhere. Since $Q_x\ll\Lambda_x$ there, the posterior has no
atoms almost surely. Conditional on $X=x$ the proposed guesses form a
countable set and have total posterior probability zero.

For $f=\ind_I/|I|$ on an open interval $I\subseteq(0,1)$, \eqref{eq:slope} bounds
$m(x)$ by $1/(|I|\min(x,1-x))$ for every $0<x<1$. It is strictly positive
because $\Lambda_x(I)>0$. Thus $X$ has a law equivalent to Lebesgue
measure, and $Q_x$ is equivalent to $\Lambda_x$ restricted to $I$.
Deleting $p$ from the possible splits leaves the mixture unchanged.
A rule correct almost surely for every remaining split would have averaged
success one, contradicting the zero probability just established.
\end{proof}

\para{How much uncertainty remains?}
The posterior is continuous, yet it lives on a set of zero length.
For a measure $\sigma$ write $U(z,r)=(z-r,z+r)$ and define the local
dimension at $z$ by the limit of $\log\sigma(U(z,r))/\log r$ as $r\downarrow0$
when this limit exists.

\begin{theorem}[Posterior dimension]\label{thm:dimension}
Under the assumptions of Corollary~\ref{cor:guess}, for almost every
observation $x$ and $Q_x$-almost every $a$,
\begin{equation}\label{eq:dimension}
 \lim_{r\downarrow0}\frac{\log Q_x(U(a,r))}{\log r}
   =\frac{H(p)}{\chi(a,p)}
   :=\frac{-p\log p-(1-p)\log(1-p)}
           {-p\log a-(1-p)\log(1-a)}.
\end{equation}
The posterior is almost surely singular continuous. For the uniform
prior on an open interval $I$ these conclusions hold for the version
above at \emph{every} $0<x<1$, and $Q_x$ gives positive mass to every
open subinterval of $I$.
\end{theorem}

\begin{proof}
Fix $x\in(0,1)$. First transfer small intervals between the two axes.
For $a\in(0,1)$, $c=\min(x,1-x)/2$, $C=2/\min(a,1-a)$ and
$0<r<1/C$ we have
\begin{equation}\label{eq:balls}
 B_{a,p}(U(x,cr))\ \le\ \Lambda_x(U(a,r))\
                \le\ B_{a,p}(U(x,Cr)).
\end{equation}
If $|\pi_a(\omega)-x|<cr$, the ordinates between these two positions
stay at distance at least $c$ from the endpoints. By \eqref{eq:slope}
the parameter displacement to $T_x$ is less than $r$. Conversely, if
$|T_x-a|<r$, then along that parameter segment $J\le C$.

The address used below determines the parameter $a=T_x(\omega)$.
We therefore need a single set of addresses that works for every $a$.
For $\nu_p$-almost every address the frequency of zeros tends to $p$
and the initial run length $k_n$ after digit $n$ is $o(n)$. The latter
follows by summing $p^{\lceil\epsilon n\rceil}+(1-p)^{\lceil\epsilon n\rceil}$
for each positive rational $\epsilon$. Fix such an address.
For any $a$, the length $L_n$ and $B_{a,p}$-mass $W_n$ of its depth-$n$
cell satisfy
\[
 \log L_n=-n\chi(a,p)+o(n),\qquad \log W_n=-nH(p)+o(n).
\]
The distance of $\pi_a(\omega)$ to either end of this cell is at least
$L_n\min(a,1-a)^{k_n+1}$, by the first change in the tail. Thus the ball
of this radius has mass at most $W_n$, while the ball of radius $L_n$
has mass at least $W_n$. Both radii have logarithm $-n\chi(a,p)+o(n)$.
Taking depths on either side of $|\log r|/\chi(a,p)$ by factors
$1\pm\epsilon$ and letting $\epsilon\downarrow0$ gives local dimension
$H(p)/\chi(a,p)$ at $\pi_a(\omega)$.

Now set $a=T_x(\omega)$. By \eqref{eq:balls}, $\Lambda_x$ has the
claimed dimension at $\Lambda_x$-almost every $a$. Wherever $Q_x$
is defined by normalization it is absolutely continuous with respect
to $\Lambda_x$. By the differentiation theorem for measures on the line,
the ratio of their masses on $U(a,r)$ tends to the finite, positive
density $\mathrm dQ_x/\mathrm d\Lambda_x$ at $Q_x$-almost every $a$.
Thus the dimension is unchanged. Since $\chi(a,p)$ attains its minimum
$H(p)$ only at $a=p$ and $Q_x$ has no atom there, this dimension is
strictly below one $Q_x$-almost everywhere. That excludes an absolutely
continuous part, on which differentiation would give dimension one.
The interval assertion follows from the equivalence proved above.
\end{proof}

\para{Why the dimension varies.}
Subtracting $H(p)$ from $\chi(a,p)$ in \eqref{eq:dimension} gives
$p\log(p/a)+(1-p)\log((1-p)/(1-a))$, the relative entropy in Section~1.
Since $\partial_a\chi(a,p)=(a-p)/(a(1-a))$, each value of $d_p$ has
at most two preimages. The posterior is atomless, so the local dimension
at a random draw from it also has an atomless law. Thus the posterior
is not exact-dimensional. This holds almost surely for any prior density
and at every interior $x$ for the specified uniform-interval posterior.

\para{Dimension of a set carrying the posterior.}
For the uniform prior on $I$ and every $0<x<1$,
\begin{equation}\label{eq:full-dim}
 \inf_{E\ {\rm Borel},\ Q_x(E)=1}\dim_{\rm H} E
   = d_I := \sup_{a\in I} H(p)/\chi(a,p).
\end{equation}
Thus if $p\in\overline I$, every full set has dimension one, even though
some have length zero. Indeed, for $0<s<d_I$ the local dimension exceeds
$s$ on a set of positive mass by continuity and full support.
Within any full set take a positive part where $Q_x(U(a,r))\le r^s$
for all $r<1/k$ for one common $k$. In a cover by sufficiently short
intervals, each interval meeting this part lies in a ball of twice its
length centered on it. Hence the sum of the $s$th powers of the lengths
is bounded below.

Conversely, for $s>d_I$ almost every $a$ under $Q_x$ satisfies
$Q_x(U(a,2^{-n}))\ge 2^{-ns}$ eventually. At depth $n$ at most
$3\cdot2^{ns}$ dyadic bins contain such a point, since each bin and its
two neighbors cover the ball and the triples overlap at most threefold.
For each fixed onset the resulting covers give dimension at most $s$.
Take the countable union over onsets and let $s$ decrease to $d_I$.

\para{Which sets of splits permit recovery?}
Corollary~\ref{cor:guess} excludes recovery on any Borel set of positive
length. The general theory guarantees recovery on some nonempty perfect
subset of this parameter interval \cite[comment after Example~1.4]{MPW}.
Here we give a condition on a \emph{prescribed} set.

\begin{proposition}[Thin parameter sets]\label{prop:thin}
Fix $0<p<1$. Let $K\subset(0,1)$ be an increasing union of compact
sets $F_j$ of lower box dimension zero. One Borel function of $X$
equals $a$ almost surely under $B_{a,p}$ for every $a\in K$.
\end{proposition}
\begin{proof}
Fix $j$ with $F_j\ne\varnothing$. Take $D$ large enough for
\eqref{eq:net} on a compact interior square containing $F_j\times\{p\}$.
Let $N(t)$ be the least size of a $t$-net in $F_j$. By assumption
$\liminf_{t\downarrow0}\log N(t)/\log(1/t)=0$. Rounding $-\log_2(t)/D$
down gives a subsequence of depths with $N(2^{-Dn})=\exp(o(n))$.

On such a net maximize the observed dyadic bin probability with fixed
tie breaking. Since $a\mapsto B_{a,p}$ is continuous and injective
by Lemma~\ref{lem:rigid}, compactness gives uniform positive separation
in $\dist$ for parameter distances at least $1/(2j)$ whenever such
pairs exist. For large $n$ every net point at distance at least $1/j$
from the truth has this separation from the nearest net point.
As in Lemma~\ref{lem:learn}, under the latter law the chance of any
such competitor winning or tying is at most $\exp(o(n))C_j e^{-c_j n}$
by Proposition~\ref{prop:dyadic}. Switching to the true law costs
uniformly $o(1)$ by \eqref{eq:net}. Choose a depth $n_j$ with total
error at most $2^{-j}$. Each $a\in K$ lies in all sufficiently late
$F_j$, so summability gives almost sure convergence to $a$. Take the
limit with a fixed default off the Borel set of convergence.
\end{proof}

For instance, the splits $\tfrac14+\tfrac14\sum_{i\ge1}\epsilon_i2^{-i^2}$
with $\epsilon_i\in\{0,1\}$ form an uncountable compact set.
Keeping the first $\lceil\sqrt n\rceil$ digits gives a $2^{-n}$-net
with at most $2^{\lceil\sqrt n\rceil}$ points.

\newpage
\begin{corollary}[Changing the coin bias]\label{cor:bias}
Give $A$ the same uniform prior on a nonempty open interval
$I\subseteq(0,1)$ for every $0<p<1$. The laws of $X$ are all equivalent
to Lebesgue measure. For each fixed $0<x<1$, the posteriors $Q_{x,p}$
obtained by normalizing \eqref{eq:posterior} are mutually singular for
distinct biases. In fact one Borel function $R$ satisfies
\[
 Q_{x,p}\{a:R(x,a)=p\}=1\qquad(0<x<1,\ 0<p<1).
\]
\end{corollary}
\begin{proof}
The marginal assertion follows from \eqref{eq:posterior}. Read the address
of $x$ in the grid of split $a$, going right at ties. Each digit is Borel
in $(x,a)$ by iteration of the inverse branches. Let $R(x,a)$ be the limiting
frequency of zeros, with value zero if the limit fails to exist. By the
strong law, $\nu_p$-almost every $\omega$ has frequency $p$. Such a sequence
has no constant tail. It is therefore the unique address of $\pi_a(\omega)$
for every $a$, since a point with two addresses is a cell boundary.
Thus $R(x,T_x(\omega))=p$ for every interior $x$ on this same event.
Weighting the addresses as in \eqref{eq:posterior} preserves null sets.
The level sets for distinct biases are disjoint.
\end{proof}

The rule uses \emph{both} the point and the split. From the point alone
one cannot even distinguish two proposed biases almost surely under this
prior. Once the split is given, the same rule works for every bias.

\para{Scope.}
The recovery rules use infinite precision. Proposition~\ref{prop:dyadic}
gives no finite error bound after the data-dependent selection in
Lemma~\ref{lem:window}. Even for a known split, locating a cell of
very small positive mass may require high precision. In the point model,
which other sets of splits allow one rule to work? Can a fixed finite
number of independent draws from $B_{a,p}$ recover every $a$ in an
interval at known $p$? In Lemma~\ref{lem:learn} the required list length
can depend on the accuracy.

\para{A note on process.}
Learned Response Labs is a research collaboration between the author
and AI systems. The author directed this work. OpenAI ChatGPT supplied
an initial argument for pairwise singularity, the zero-success argument
for a uniform interval prior and the comparison across coin biases.
OpenAI Codex developed the common recovery
rule and the posterior analysis, drafted the manuscript and wrote the
finite checks. A separate Codex session reviewed the arguments. These
reviews used models from the same family. The results are proof
candidates pending external mathematical review.

\end{document}